\documentclass{article}
\usepackage[english]{babel}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\DeclareMathOperator{\supp}{Supp}
\DeclareMathOperator{\rad}{rad}

\newcommand{\rodd}{\rad_{\mathrm{odd}}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}

\title{Multiplicative independence across\\ triangular numbers with a fixed prime support}
\author{Timothy DeLise}
\date{}

\hypersetup{pdftitle={Multiplicative independence across triangular numbers with a fixed prime support},
  pdfauthor={Timothy DeLise}}

\begin{document}
\maketitle

\begin{abstract}
Write $T_n=n(n+1)/2=A_n B_n$, where $A_n$ is the odd member of $n,n+1$ and $B_n$ is half the even member. Fix the exact set of prime divisors of $T_n$, of size $m\ge3$. Assuming a lower bound for the odd radical of a neighbour of a high power or twice a high power, we prove that no two of these factors from distinct indices are powers of a common integer. In particular, at most $m$ indices have a prime power among their two factors. This count is unconditional when the prescribed set contains 2. We prove the independence assertion unconditionally for indices with $n+1<2^{1200}$ by lifting roots modulo prime powers. We also give an unconditional determinant constraint when the same pair of primes occurs twice in a fixed role.
\end{abstract}

\section{Introduction}

For $n\ge1$, let $A_n$ be the odd member of $n,n+1$ and let $2B_n$ be the even member. Then
\[
 T_n=\frac{n(n+1)}2=A_nB_n,\quad
 |A_n-2B_n|=1,\quad \gcd(A_n,B_n)=1.
\]
Write $\supp(t)$ for the set of primes dividing a positive integer $t$. Write $\rad(t)$ and $\rodd(t)$ for the products of the distinct primes and the distinct odd primes dividing $t$, respectively. Given a set $S$ of $m\ge3$ primes, put
\[
 \mathcal T(S)=\{n\ge1:\supp(T_n)=S\}.
\]
Membership requires every prime in $S$ to occur. Both $A_n$ and $B_n$ exceed one for these indices since otherwise $n\le2$.

For $u>1$ write
\[
  e(u)=\gcd_{p\mid u}\nu_p(u),\qquad
  \rho(u)=\prod_{p\mid u}p^{\nu_p(u)/e(u)}.
\]
Thus $u=\rho(u)^{e(u)}$. Two integers $u,v>1$ are multiplicatively dependent if $u^i=v^j$ for some positive integers $i,j$. By unique factorization this is equivalent to $\rho(u)=\rho(v)$.

\begin{theorem}\label{main}
Let $n,n'\in\mathcal T(S)$ be distinct. Choose $U$ from $\{A_n,B_n\}$ and $V$ from $\{A_{n'},B_{n'}\}$, in either role.
\begin{enumerate}
\item If $\max(n+1,n'+1)<2^{1200}$, then $\rho(U)\ne\rho(V)$.
\item Assuming Hypothesis~\ref{hyp}, we have $\rho(U)\ne\rho(V)$ without any restriction on the indices.
\end{enumerate}
\end{theorem}

\begin{hypothesis}\label{hyp}
Let $x\ge3$ and $L\ge4$ be integers, with $x$ divisible by an odd prime. Let $C\in\{1,2\}$, $Z=Cx^L\ge2^{1200}$ and $N=Z\pm1$. If $4\nmid N$, then
\[
 \rodd(N)\ge Z^{1/24}.
\]
\end{hypothesis}

Section~\ref{inputs} derives this hypothesis from either of two external statements, a rational case of the cyclic height inequality in Hotta \cite[Theorem 2.1]{hotta} or a case of Ju's cubic bound \cite[Proposition 6.2]{ju}. Both are treated as assumptions. The finite assertion uses neither.

\paragraph{How to apply the theorem.}
For each of the two factors, divide its prime exponents by their gcd. Under either part of the theorem, the resulting vector, indexed by $S$ with zeros off its support, identifies at most one index. For example,
\[
 T_{1124}=1125\cdot562=(3^2\cdot5^3)(2\cdot281).
\]
For $S=\{2,3,5,281\}$ this rules out $3^4\cdot5^6$ in either role at a different index. In fact this example is unconditional at all heights by Lemma~\ref{neighbours}(2), since the complementary support contains 2 and 281.

 The restriction $m\ge3$ is necessary. The triangular numbers $T_5=5\cdot3$ and $T_9=9\cdot5$ both have support $\{3,5\}$ and the factor 5 switches roles.

\begin{corollary}\label{singleton}
Call $n$ a singleton index if $A_n$ or $B_n$ is a prime power. At most $m$ singleton indices in $\mathcal T(S)$ satisfy $n+1<2^{1200}$. The same bound holds for all singleton indices if $2\in S$ or if Hypothesis~\ref{hyp} holds.
\end{corollary}
\begin{proof}
Assign to such an index the prime in the prime power. The other factor contains at least two distinct primes. Two occurrences of the same assigned prime would give identical values of $\rho$. Apply Theorem~\ref{main} for the finite and conditional assertions. The elementary case $2\in S$ is proved in Section~\ref{elementary}.
\end{proof}

Tian's conjecture \cite[Section 1, conjecture (3)]{tian} asks whether $|\mathcal T(S)|\le m$, since $1^3+\cdots+n^3=T_n^2$. For $m=3$ every index is a singleton. The prime assignment and the small subgroup used below originate in the three-prime argument \cite{three}. Here we allow an arbitrary common base and replace the enumeration of products of two prime powers by a search for roots modulo one prime power. For $m\ge4$ the corollary does not count indices where both factors have at least two prime divisors. Section~\ref{det} exhibits such indices with the same partition of $S$.

\section{Elementary exclusions}\label{elementary}

\begin{lemma}\label{neighbours}
Fix an integer $r\ge2$ and a nonempty set $R$ of odd primes. Among pairs $(u,\eps)$ with $u$ a positive integer and $\eps\in\{-1,1\}$, require the odd prime divisors of $r^u+\eps$ to be exactly $R$. There is at most one such pair in each of the following cases.
\begin{enumerate}
\item $r$ is even, and either $r>2$ or $|R|\ge2$.
\item $r$ is odd and $4\mid r^u+\eps$.
\item $r$ is odd and $\nu_2(r^u+\eps)=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $P\ge2$ and odd $d>1$ the quotients
\[
 \frac{P^d-1}{P-1},\qquad \frac{P^d+1}{P+1}
\]
are odd. The first is also odd when $P$ is even and $d$ is even. If each prime of such a quotient divides its denominator, then the quotient divides $d$. Indeed, at each odd prime of the denominator, lifting the exponent gives valuation $\nu_q(d)$ for the quotient. The minus quotient exceeds $d$. For the plus quotient the lower bound $P^{d-2}(P-1)+1$ exceeds $d$ except at $(P,d)=(2,3)$.

Suppose that two distinct pairs have exponents $u,v$. Set $g=\gcd(u,v)$ and $P=r^g$. For equal signs assume $u<v$.

\emph{Two minus signs.} Each $q\in R$ divides $P-1$ since
$\gcd(r^u-1,r^v-1)=r^g-1$. In case 2 we have $4\mid P-1$. If $v/g$ were even in this case, $P+1$ would divide $r^v-1$ and, being $2$ modulo 4 and greater than 2, would contribute an odd prime outside $R$. In case 3 both exponents are odd, since an odd square is 1 modulo 8. The minus quotient with $d=v/g$ now gives a contradiction in all cases.

\emph{Two plus signs.} The order of $r$ at any $q\in R$ divides $2u$ but not $u$, and likewise for $v$. Hence $\nu_2(u)=\nu_2(v)$, both $u/g,v/g$ are odd, and the order divides $2g$ but not $g$. Thus $q\mid P+1$. The plus quotient with $d=v/g$ gives a contradiction unless $P=2$ and $d=3$. Then $r=2$ and $R=\{3\}$, excluded by case 1.

\emph{Opposite signs.} Let the minus sign occur at $u$ and the plus sign at $v$, without ordering the exponents. The order at each $q\in R$ divides $u$ and $2v$ but not $v$. Thus $u/g$ is even and $v/g$ odd, and each $q\in R$ divides $P+1$. This excludes case 3. Since $P-1\mid r^u-1$, every odd prime of $P-1$ would divide $P+1$, which is impossible. For even $r$ this forces $P-1=1$ and again $r=2$, $R=\{3\}$. In case 2 the plus sign gives $P\equiv3\pmod4$, so $P-1=2$ and $P+1=4$, contrary to $R\ne\varnothing$.
\end{proof}

Suppose that Theorem~\ref{main} fails at two distinct indices, so $U=x^u$ and $V=x^v$ for a common integer base $x>1$. Put $P=\supp(x)$ and $Q=S\setminus P$. Coprimality shows that the other factor at each index has support $Q$. A factor, its role and the sign determining its neighbour specify the index uniquely.

If $P=\{2\}$, the full even members $2B$ are powers of 2 and Lemma~\ref{neighbours}(1) applies with $R=Q$, since $|Q|\ge2$. The case $Q=\{2\}$ follows by exchanging the factors. If $2\in Q$ and $|Q|\ge2$, then $U,V$ are both odd members $A$ and $4\mid 2B$. Apply Lemma~\ref{neighbours}(2) with $R=Q\setminus\{2\}$. In particular, no assigned prime can repeat when $2\in S$, as required for Corollary~\ref{singleton}.

If $Q$ is a single odd prime, the complementary factors are powers of that prime. Exchange the factors, using that prime as the new base. The new complement has at least two primes, and if it contains 2 the preceding argument applies. Thus we may assume throughout the remaining proof that $x$ has an odd prime divisor and $Q$ consists of at least two odd primes.

\section{A small subgroup from two indices}\label{subgroup}
Set $M=\prod_{q\in Q}q\ge15$. According as the power of $x$ is $A$ or $B$, each index has one of the following forms with $\supp(Y)=Q$:
\[
 \mathrm{I}:\quad x^a\pm1=2Y,\qquad
 \mathrm{II}:\quad 2x^a\pm1=Y.
\]
In I, $x$ is odd and the left side has 2-adic valuation one. Two instances of I are excluded by Lemma~\ref{neighbours}(3). Two instances of II with equal exponents must have different signs, forcing $M\mid2$.

In a mixed pair, let $L$ be the exponent in I and put $k=L$, $C=1$. For two instances of II with exponents $a<L$, put $k=L-a$, $C=2$. In each case set $Z=Cx^L$ and take $N=Z\pm1$ from the selected index. Its odd radical is $M$ and $4\nmid N$. Modulo $M$, type I or division of the two type II congruences gives $x^k\equiv\pm1$. An instance of II gives $2\equiv\pm x^{-a'}\pmod M$ for some exponent $a'$. Consequently
\begin{equation}\label{gap}
 M\mid 2^k\pm1,\qquad 4\le k\le L.
\end{equation}
The lower bound follows from $2^3+1<15$. In a mixed pair we need no upper bound on the exponent in II.

Following \cite[Lemma 3.1]{three}, consider $(\Z/M\Z)^\times/\{\pm1\}$. The subgroup generated by the class of $x$ has order at most $k$. Every $2^i x^j<M/2$, $i,j\ge0$, belongs to it. These integers are distinct since $x$ has an odd prime divisor. Two different integers in this range can neither coincide nor be negatives modulo $M$. Rounding both coordinates down in the first-quadrant triangle $u+v\log_2 x<\log_2(M/2)$ covers it by unit squares based at the counted lattice points. Hence, for $h=\log_2 Z$,
\begin{equation}\label{bound}
 \frac{(\log_2(M/2))^2}{2\log_2 x}\le k,
 \qquad \log_2 M\le1+\sqrt{2h}.
\end{equation}
For $h\ge1200$ we have $1+\sqrt{2h}<h/24$ (at 1200, $2400<49^2$, and the difference increases). This leaves only $x^L<2^{1200}$ under Hypothesis~\ref{hyp}.

\section{An exact finite check}\label{finite}
\begin{proposition}\label{finiteprop}For the choices in Section~\ref{subgroup}, no repetition is possible when $x^L<2^{1200}$.\end{proposition}
\begin{proof}Let $T$ be the odd part of $N$. We test the necessary condition $\rad(T)\mid b$ for $b=2^k\pm1$, allowing both signs of $b$ independently of the sign of $N$. The type constraints are $C=1$, $k=L$, $x$ odd, or $C=2$, $4\le k<L$, $x$ arbitrary. We allow every integer $x\ge3$ subject to these conditions, $4\nmid N$ and $x^L<2^{1200}$.

\paragraph{Small exponents, 4 through 80.}
We avoid enumerating the exponent vectors of $T$.\par\smallskip
\emph{Claim.}
If $\rad(T)\mid b$, some prime $q\mid b$ admits an $e\ge1$ such that
\[
 q^{e-1}\le x<q^e,\qquad Cx^L\pm1\equiv0\pmod{q^e}.
\]

Indeed, there are fewer than $k$ distinct primes in $T$, since $3^k>2^k+1$. If each maximal prime power in $T$ were at most $x$, then $T\le x^{k-1}\le x^{L-1}$. But $T\ge(x^L-1)/2>x^{L-1}$. Use the first power of the resulting prime exceeding $x$.
Thus $x$ itself is the least positive representative of a root modulo $q^e$. For each $q\mid b$ we need only lift until the first level satisfying $(q^e)^L\ge2^{1200}$, inclusive. Indeed the next level requires $x\ge q^e$. The first two implementations use tables covering all 154 signed values of $b$ for $4\le k\le80$. Complete division verifies the support of each. For each of 319 odd primes $q$, the tables give the prime support of $q-1$ and a witness $g$ with
\[
 g^{q-1}\equiv1\pmod q,\qquad
 \gcd(g^{(q-1)/r}-1,q)=1\quad(r\mid q-1,\ r\text{ prime}).
\]
At every prime divisor of $q$ the order is $q-1$, proving primality. This recursion starts at 2.

For $f(X)=CX^L\pm1$, each root $z$ modulo $q$ satisfies $z^{2kL}\equiv1\pmod q$ since $z^L\equiv\pm C^{-1}$ and $2^{2k}\equiv1\pmod q$. The first program enumerates the subgroup of order $\gcd(q-1,2kL)$ using $g$. For $m=q^e$ and a root $z$ modulo $m$ the next digit satisfies
\[
 f(z)/m+jf'(z)\equiv0\pmod q,\qquad 0\le j<q.
\]
If the derivative vanishes the program takes all digits or none. Keep only representatives $q^{e-1}\le x<q^e$ satisfying the base, parity and size constraints above. Every eligible root is tested by stripping $\gcd(T,b)$ repeatedly from $T$ until reaching 1 or finding a coprime remainder. A second program lifts a primitive root and the exponent of 2 in that generator, then solves a linear congruence for the exponent of each root. It tests divisibility using modular powers. The root and test counts agree after weighting by the choices of $b$ and $q$. The last column counts inclusions before imposing $M\ge15$.
\begin{center}
\begin{tabular}{crrr}
\hline
$C$ & Roots & Tests & Inclusions\\
\hline
1 & 117,170 & 15,101 & 1\\
2 & 259,746 & 168,450 & 0\\
\hline
\end{tabular}
\end{center}
The only inclusion is $x=3$, $L=k=5$, $b=33$, $N=3^5-1=242$, $T=121$. Its radical is 11, less than 15. The second implementation discards this case separately when it sees that $T$ is a power of a single prime.

\paragraph{Large exponents, 81 and above.}
We have $x<2^{1200/81}<32768$. Direct enumeration gives 309,348 pairs $(x,L)$, including even bases. In a mixed pair the 154,874 odd-base pairs each have one sign with $4\nmid N$. For two instances of II there are 115,206,476 choices including both signs of $N$, all gaps and both signs of $b$. No inclusion survives. A second enumeration reverses the loop order and tests support against the product of the possible $b$'s before testing individual values. For any positive $u$, support inclusion in $b$ is equivalent to $b^{\mathrm{bitlength}(u)}\equiv0\pmod u$. Appendix~\ref{audit} gives a further check with a weaker filter and includes the complete code for it.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
By Section~\ref{elementary} any remaining repetition yields the data of Section~\ref{subgroup}. Proposition~\ref{finiteprop} forces $x^L\ge2^{1200}$. Since $x^L\le Z\le\max(n+1,n'+1)$, this proves part 1. Under Hypothesis~\ref{hyp}, the resulting inequality $\log_2 M\ge h/24$ contradicts \eqref{bound}, proving part 2.
\end{proof}

\section{Two sufficient height inputs}\label{inputs}
\subsection{A cubic bound for neighbours}
Put $M=\rodd(N)$ and $h=\log_2 Z$ as in Section~\ref{subgroup}. It suffices to assume the assertion of \cite[Proposition 6.2]{ju} for consecutive positive integers $Z,N$ with $c=\max(Z,N)\ge2^{1200}$. Apply it to the coprime triple $1+\min(Z,N)=c$. This gives $c<\rad(ZN)^3$. Since $\rad(ZN)\le 2xM$ even for composite $x$, and $x\le Z^{1/4}$,
\[
 \log_2 M>h/3-h/4-1=h/12-1>h/24.
\]
No small-height part of that preprint is needed.

\subsection{A direct spectral specialization}
Alternatively, assume the printed cyclic height inequality \cite[Theorem 2.1]{hotta}, attributed there to OpenAI \cite{OpenAI}. We detail the change from \cite[Section 5]{three} to a composite base. Write $H=\log Z$ with natural logarithms and take $t=\alpha=\pm Z$ with $|t-1|=N$, $\beta=1$ and parameter $q=3/2$. Then $t\ne\pm1$ is rational, so all its conjugates equal $t$. Since $\beta=1$, the denominator allowances $b_s$ can all be zero. Take $A_*=2H/3+\log2\ge9$, dominating $\log(1+Z^{2/3})$. The theorem bounds admissible gains of finite support by
\[
 \sum_s g_s\log s\le A_*+\tfrac12\log3+\max(0,\log3+B(q))<\tfrac23H+3
\]
since $B(q)=8\log(3/2)+2\log2-4.83<0$.

For a prime $s$ put $w=\mathbf1_{s=3}$. The jets of \cite[Section 2.1]{hotta} satisfy $v_s(Du)\ge\max(0,v_s(u)-1)$ on nonzero integers. Indeed the product inequality at $1\cdot1$ gives integrality at 1. The sum inequality at $0+0$ gives $D0=0$. Apply it at $1+(-1)$ and then induct to obtain integrality on all integers. The product inequality applied successively to $s^m$ and to $s^m u_0$, with $u_0$ a unit, gives the bound. This applies in every embedding.

At $s\mid N$ put $m=v_s(N)=v_s(t-1)$ and choose $j=0$ in the local conditions of \cite{hotta}. Away from 3 take the light gain 0 at $m=1$ and active $c=d=m-1$ for $m\ge2$. At 3 take $c=d=m-5/2$ for $m\ge3$. The active choices satisfy $m>3w/2$ and $0\le d=c=m-3w/2-1$. The available gain is $w+\lambda c$ with
\[
 \lambda=4\big(\sqrt{(3/2)(3/4)^{1/4}}-1\big)>18/25,
 \qquad (3/2)^4(3/4)>(59/50)^8.
\]
At 3 with $m=1,2$ use the inactive unit gain $-1/2$. For $m\ge3$ at 3, the available gain exceeds $(18/25)(m-1)$ minus $2/25$. Thus $g_s=(18/25)(m-1)-2w$ is allowed throughout $N$.

At $s\nmid N$ take the inactive gain $-w/2+\min(0,v_s(t)/3-e)$ with $e=0$ on units and 1 otherwise. Every prime of $x$ occurs in $Z$ to order at least $L\ge4$. Only the coefficient 2 can cost an additional $2/3$. Hence $N\ge Z/2$ and $\rad(N)\le2M$ give
\[
 \tfrac{18}{25}\big(H-\log(4M)\big)-2\log3-\tfrac23\log2<\tfrac23 H+3.
\]
It follows that $\log M>(2/27)H-10>H/24$ since $H\ge1200\log2$. The two sufficient inputs share spectral machinery. Neither is independently verified here.

\section{A sharp restriction for two pairs of primes}\label{det}
For $m=4$ call an index balanced if its two factors each have two distinct prime divisors. Under either part of Theorem~\ref{main}, whenever the same pair of primes reappears as a factor support, the determinant of the two exponent vectors is nonzero, even if the pair switches roles. For certain fixed roles an elementary divisibility statement gives more.

\begin{proposition}\label{div}
Suppose $n,n'\in\mathcal T(S)$ are distinct. Take $(F,F')=(A_n,A_{n'})$, or take $(F,F')=(2B_n,2B_{n'})$ when $2\in S$. Let $F=p^a q^b$, $F'=p^c q^d$ with the same two distinct primes and positive exponents. Write $G$ for the gcd of the two opposite members of the consecutive pairs (using the full even members). Write $\bar p,\bar q$ for the classes in $(\Z/G\Z)^\times/\{\pm1\}$. Then unconditionally
\[
 0\ne ad-bc,\qquad
 \#\langle \bar p,\bar q\rangle\mid (ad-bc).
\]
\end{proposition}
\begin{proof}
For two odd members, nonvanishing follows from Lemma~\ref{neighbours}(2) or (3), except when the complementary support is $\{2\}$. In that case apply part (1) to the opposite powers of 2. For full even members, a common base $r$ would be even with an odd prime divisor. The two opposite members are odd and have the same nonempty support, so Lemma~\ref{neighbours}(1) applies directly.

The map $(i,j)\mapsto p^i q^j$ modulo $G$ up to sign is defined on $\Z^2$. Its kernel contains $(a,b),(c,d)$ because $F,F'\equiv\pm1\pmod G$. Their span over $\Z$ has index $|ad-bc|$, so the order of the image divides that index.
\end{proof}

In particular, counting $p^i q^j<G/2$ as in Section~\ref{subgroup} gives
\[
 |ad-bc|\ge \frac{\log^2(G/2)}{2\log p\log q}.
\]
Here $G\ge2$ since a prime in the nonempty complement divides both opposite members. For the even side we use the exponents in $2B$, including the extra factor of 2. Theorem~\ref{main} concerns $B$ itself.

\medskip
\noindent For instance $S=\{2,3,5,19\}$ admits the following indices:
\[
\begin{array}{c|rr}
 n & A_n & B_n\\\hline
75 & 3\cdot5^2&2\cdot19\\
95 &5\cdot19&2^4\cdot3\\
360 &19^2&2^2\cdot3^2\cdot5\\
1215 &3^5\cdot5&2^5\cdot19
\end{array}
\]
At 75 and 1215 the odd determinant is $1-10=-9$. Here $G=\gcd(76,1216)=76$ and $5\equiv3^4$, $3^9\equiv-1$ and $3^3\not\equiv\pm1$ modulo 76. The indicated subgroup has order 9. Thus the divisibility is sharp. These indices also rule out any proof that counts at most one index per unordered partition. With $s$ singleton and $b$ balanced indices, the remaining problem is to prove $b\le4-s$.

\appendix
\section{Reproduction with a weaker filter}\label{audit}

Here is a self-contained way to check Proposition~\ref{finiteprop} without the tables used in Section~\ref{finite}. It also changes the division between the two ranges from 80 to 78. For $L\ge4$ put
\[
 E_L=4^L-1,\qquad D_L=\prod_{j=4}^{L-1}(4^j-1).
\]
Use $B=E_L$ for $C=1$ and $B=D_L$ for $C=2$, with empty product 1. This $B$ denotes a modulus, unrelated to $B_n$. Equation~\eqref{gap} implies $\rad(T)\mid B$. The converse can fail since different primes can now use different gaps and signs.

For $L\le78$, use each prime $p\mid B$ and the first $k\ge4$ with $p\mid4^k-1$. To justify the search, start with a putative solution of the \emph{original} condition. The claim in Section~\ref{finite} supplies at least one $p$ with a power exceeding $x$ and dividing $T$. This prime is in $B$. The root bound modulo $p$ holds with the first $k$ since $2^{2k}\equiv1\pmod p$. We do not apply the claim to $B$ itself. In the singular case the code generates all digits and filters them at the next iteration. For $L\ge79$ it enumerates bases directly. The inequality $3^{758}>2^{1200}$ ends the scan. Since $T<2^{1202}$, the test
\[
   T\mid\gcd(T,B)^{1202}
\]
is equivalent to $\rad(T)\mid B$.

The code below uses Python 3 with assertions enabled and SymPy for proposed factorizations. The functions \texttt{split} and \texttt{gen} certify all factors recursively by the order test in Section~\ref{finite}. The program outputs two distinct tuples $(x,L,C,s,T)$, where $N=Cx^L+s$:
\[
 (3,5,1,-1,121),\qquad (3,7,2,1,4375).
\]
The first has radical 11. In the second, $4375=5^4\cdot7$ has radical 35. Although $5\mid4^4-1$ and $7\mid4^6-1$, none of $2^k\pm1$ for $k=4,5,6$ is divisible by 35. The two primes must work at the same $k$ and with the same sign. Thus neither tuple meets the original conditions.

\begingroup
\small
\begin{verbatim}
from math import gcd
from functools import lru_cache
from sympy import factorint
if not __debug__: raise RuntimeError("Enable assertions")
assert 3**758 >= 2**1200
hits = set()

@lru_cache(None)
def split(n):
    P = [int(p) for p in factorint(n)]
    for p in P:
        assert 2 <= p <= n and n % p == 0
        gen(p)
        while n % p == 0: n //= p
    assert n == 1
    return P

@lru_cache(None)
def gen(p):
    if p == 2: return 1
    R = split(p-1)
    for g in range(2,p):
        if pow(g,p-1,p) == 1 and all(
            gcd(pow(g,(p-1)//r,p)-1,p)==1 for r in R):
            return g
    raise ValueError(p)

def roots(p,k,L,C,s):
    d = gcd(p-1,2*k*L)
    t = pow(gen(p),(p-1)//d,p)
    R = [pow(t,j,p) for j in range(d)]
    m = p
    while R:
        R = [r for r in R if (C*pow(r,L,m)+s)%m == 0]
        for r in R:
            if r >= m//p: yield r
        if m**L >= 2**1200: return
        S = []
        for r in R:
            a = C*L*pow(r,L-1,p) % p
            b = (C*pow(r,L,m*p)+s)//m
            J = [(-b*pow(a,-1,p))%p] if a else range(p)
            S.extend(r+m*j for j in J)
        R,m = S,m*p

def check(x,L,C,s,B):
    if x < 3 or (C == 1 and x%2 == 0): return
    z = x**L
    N = C*z+s
    if z >= 2**1200 or N%4 == 0: return
    u = N if C == 2 else N//2
    v = gcd(u,B)
    if v > 1 and pow(v,1202,u) == 0:
        hits.add((x,L,C,s,u))

D,first = 1,{}
for L in range(4,758):
    E = 4**L-1
    if L <= 78:
        for p in split(E): first.setdefault(p,L)
    for C,B in [(1,E),(2,D)]:
        for s in (-1,1):
            if L <= 78:
                for p,k in first.items():
                    if B%p == 0:
                        for x in roots(p,k,L,C,s):
                            check(x,L,C,s,B)
            else:
                x = 3
                while x**L < 2**1200:
                    check(x,L,C,s,B)
                    x += 1
    D *= E
print(sorted(hits))
assert hits == {(3,5,1,-1,121), (3,7,2,1,4375)}
assert 121 == 11**2 and 4375 == 5**4*7
assert all((2**k+s)%35 for k in (4,5,6) for s in (-1,1))
\end{verbatim}
\endgroup
\clearpage
\paragraph{Reproduction notes.}
The listing is available as plain text in the \texttt{verbatim} block of the LaTeX source. Save it as \texttt{relaxed.py} and run \texttt{python3 relaxed.py} with SymPy installed. The calculation was tested with Python 3.12 and SymPy 1.14. No input tables or network access are needed. A successful run prints the two tuples above and ends without an assertion failure.

The calculation in Section~\ref{finite} tests the original divisibility condition. The listing uses a larger modulus and keeps the same prime-power lifting requirement. Thus it suffices to recover the exclusion in Proposition~\ref{finiteprop}, even though its intermediate counts differ from those in Section~\ref{finite}.

\paragraph{Verification and provenance.}
The exact computations share a mathematical reduction and are not a formal proof. OpenAI's ChatGPT assisted extensively in developing and checking the arguments, writing the programs and preparing the manuscript.

\end{document}